\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[a4paper,margin=28mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,enumitem,etoolbox}
\usepackage{listings}
\usepackage{microtype,indentfirst}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,hyperfootnotes=false]{hyperref}
\usepackage{bookmark}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\DeclareMathOperator{\id}{id}
\newcommand{\inn}{\mathrm{in}}
\newcommand{\out}{\mathrm{out}}
\newcommand{\ev}{\bar 0}
\newcommand{\odd}{\bar 1}

\theoremstyle{remark}

\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Ext}{Ext}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\rk}{rk}

\DeclareMathOperator{\divisor}{div}
\newcommand{\OO}{\mathcal O_E}
\newcommand{\cA}{\mathcal A}
\newcommand{\cD}{\mathcal D}
\newcommand{\cL}{\mathcal L}
\newcommand{\cT}{\mathcal T}
\newcommand{\sHom}{\mathcal H\!om}
\newcommand{\degle}{\leq_{\mathrm{deg}}}
\newcommand{\virtle}{\leq_{\mathrm{virt}}}
\newcommand{\homle}{\leq_{\mathrm{hom}}}
\AddToHook{cmd/appendix/after}{%
}
\makeatletter
\let\OriginalAddContentsLine\addcontentsline
\let\OriginalBibliography\thebibliography
\let\OriginalLabel\label
\let\OriginalRef\ref
\newcommand{\PartContents}[1]{%
  \setcounter{section}{0}%
  \setcounter{subsection}{0}%
  \setcounter{equation}{0}%
  \setcounter{theorem}{0}%
  \section*{Contents}%
  \@starttoc{#1}%
  \renewcommand{\addcontentsline}[3]{%
    \ifstrequal{##1}{toc}
      {\OriginalAddContentsLine{#1}{##2}{##3}}
      {\OriginalAddContentsLine{##1}{##2}{##3}}}%
  \renewcommand{\thebibliography}[1]{%
    \OriginalBibliography{##1}%
    \addcontentsline{toc}{section}{\refname}}%
}
\newcommand{\FDLabel}[1]{%
  \ifstrequal{#1}{sec:intro}{\OriginalLabel{fd7:sec:intro}}{%
    \ifstrequal{#1}{thm:main}{\OriginalLabel{fd7:thm:main}}{\OriginalLabel{#1}}}%
}
\newcommand{\FDRef}[1]{%
  \ifstrequal{#1}{thm:main}{\OriginalRef{fd7:thm:main}}{\OriginalRef{#1}}%
}
\makeatother

\title{A proof and a counterexample in the representation theory of algebras}
\author{Qiyue Tang}
\date{December 5, 2026}
\hypersetup{
  pdftitle={A proof and a counterexample in the representation theory of algebras},
  pdfauthor={Qiyue Tang}
}

\begin{document}
\maketitle
\begin{abstract}
We prove Shaw's preprojective property conjecture (2005) for finite acyclic
quivers over algebraically closed fields. We answer Bongartz's question
(1996) by showing that the Hom order can hold without virtual degeneration.
\end{abstract}
\begingroup
\renewcommand{\thefootnote}{}%
\footnotetext{\textbf{Mathematics Subject Classification (2020).}
Primary 16G20, 16G10. Secondary 16S36, 14H52, 14H60.
\par\textbf{Keywords.} Preprojective algebras, Ore extensions, Hom order,
virtual degeneration, Kronecker quiver.}%
\endgroup
\tableofcontents

\clearpage
\part{Shaw's preprojective property conjecture (2005)}
\begingroup
\PartContents{shawtoc}
\section{Introduction}\label{sec:intro}

Let \(k\) be a commutative ring with identity and let \(Q\) be a finite
quiver with arrow set \(Q_1\). Write \(kQ\) for its path algebra.
The double \(\overline Q\) is obtained by adjoining an arrow
\(a^*\) opposite to each arrow \(a\) of \(Q\). The additive preprojective
algebra is
\[
 \Pi_k(Q)=k\overline Q
 \bigg/\bigg(\sum_{a\in Q_1}(aa^*-a^*a)\bigg).
\]
For a finite acyclic quiver over an algebraically closed field, its
restriction to \(kQ\) is the direct sum of one representative of every
isomorphism class of finite-dimensional indecomposable preprojective
modules. An indecomposable module is preprojective if finitely many
successive Auslander--Reiten translates reach a projective module.
The corresponding assertion holds for right modules. This decomposition
is called the \emph{preprojective property}.

The construction originates in the work of Gel'fand and
Ponomarev~\cite{GP1979}. Dlab and Ringel~\cite{DR1980} extended the
preprojective construction and its decomposition theorem to modulated
graphs. Baer, Geigle and Lenzing~\cite{BGL1987} developed a graded
construction using inverse Auslander--Reiten translation for hereditary
Artin algebras. Ringel~\cite{Ringel1998} explained the relation between the
quiver presentation and the module-theoretic construction. These results
connect the multiplication in \(\Pi_k(Q)\) with the preprojective component
of the module category of \(kQ\).

Crawley-Boevey and Shaw~\cite{CBS2006} introduced multiplicative
preprojective algebras in their study of Katz's middle convolution and the
Deligne--Simpson problem. In the multiplicative presentation, the elements
\(1+aa^*\) and \(1+a^*a\) are inverted, and the additive vertex relations
are replaced by ordered product relations. The parameters are scalars
attached to the vertices. We write \(\Lambda_k^1(Q)\) for the algebra
whose parameters all equal \(1\), with its chosen order of factors.
The original arrows give specified copies of \(kQ\) in both algebras.

In his 2005 thesis, Shaw~\cite[Conjecture~5.1.1]{Shaw2005} conjectured that
\(\Lambda_k^1(Q)\) has the preprojective property. Section~5.1 of that
thesis formulates the question as an isomorphism between
\(\Lambda_k^1(Q)\) and \(\Pi_k(Q)\) as \(kQ\)-modules.
Shaw established the assertion for type \(A_n\), for the displayed inward
orientation of \(D_4\), and for the two-arrow Kronecker quiver
\cite[Lemmas~5.1.2--5.1.3 and Theorem~5.1.4]{Shaw2005}.
His discussion of type \(A_n\) explicitly keeps track of the prescribed
\(kQ\)-action.

We prove the following module comparison over a general base ring.
The finite quiver in the statement may have loops, oriented cycles,
parallel arrows, and several connected components.

\begin{theorem}\label{thm:main}
Let \(k\) be a commutative ring with identity, let \(Q\) be a finite
quiver, and fix an order for the multiplicative factors at each vertex.
Set \(A=kQ\). There exist an isomorphism of left \(A\)-modules
\[
 \Phi_L:{}_A\Pi_k(Q)\longrightarrow{}_A\Lambda_k^1(Q)
\]
and an isomorphism of right \(A\)-modules
\[
 \Phi_R:\Pi_k(Q)_A\longrightarrow\Lambda_k^1(Q)_A.
\]
Both maps restrict to the identity on \(A\).
\end{theorem}

For an algebraically closed field \(k\) and a finite acyclic quiver,
write \(\mathcal P_L(A)\), respectively \(\mathcal P_R(A)\), for a set
containing one representative of each isomorphism class of
finite-dimensional indecomposable preprojective left, respectively
right, \(A\)-modules.

\begin{corollary}[Shaw's conjecture]\label{cor:shaw}
Let \(k\) be an algebraically closed field and let \(Q\) be a finite
acyclic quiver. Then
\[
 {}_{kQ}\Lambda_k^1(Q)\cong
       \bigoplus_{M\in\mathcal P_L(kQ)}M,
 \qquad
 \Lambda_k^1(Q)_{kQ}\cong
       \bigoplus_{N\in\mathcal P_R(kQ)}N.
\]
\end{corollary}

The preprojective property in Shaw's
Definition~1.3.3 is stated for a finite-dimensional base algebra.
Here that base algebra is \(kQ\) for a finite acyclic \(Q\).
Theorem~\ref{thm:main} also answers the module-isomorphism question for
every finite \(Q\), with the original arrow action retained.

Several later results concern algebra isomorphisms and the geometry of
the associated representation spaces. Crawley-Boevey
\cite[Corollary~1]{CB2013} proved that the additive and undeformed
multiplicative algebras of a Dynkin quiver are isomorphic over
\(\mathbb C\), using monodromy for systems of vector bundles and
logarithmic connections. Kaplan~\cite[Theorem~1.2]{Kaplan2023} obtained
the precise criterion over a commutative ring: in type \(D\), the prime
\(2\) must be invertible; in types \(E_6,E_7\), the primes \(2,3\);
and in type \(E_8\), the primes \(2,3,5\). His explicit algebra
isomorphisms and Hochschild-homology obstructions describe the dependence
on the base ring. Theorem~\ref{thm:main} concerns the specified left and
right path-algebra actions and applies in every characteristic.

Over a field, Kaplan and Schedler~\cite{KS2023} proved the
\(2\)-Calabi--Yau property for connected quivers containing an unoriented
cycle, together with free-product and center results.
Over an algebraically closed field of characteristic zero, they obtained
a formal local comparison of multiplicative and ordinary quiver varieties.
The module comparison here is obtained directly from finite algebraic
constructions.

We grade \(\Pi_k(Q)\) by the parity of the number of reverse arrows.
Let \(\sigma\) act by \(1\) on the even part and by \(-1\) on the odd
part. An odd \(\sigma\)-derivation \(\delta\), with \(\delta^2=0\),
gives an extension
\[
 D=\Pi_k(Q)\langle s\rangle/
       \bigl(sx-\sigma(x)s-\delta(x),\ s^2-1\bigr),
\]
where \(s\) is a new symbol and \(x\) ranges over \(\Pi_k(Q)\).
Both \(D=\Pi_k(Q)\oplus\Pi_k(Q)s\) and
\(D=\Pi_k(Q)\oplus s\Pi_k(Q)\) have unique normal forms.
For each additive prefix \(U\) at a vertex \(v\), let \(e_v\) denote
the trivial path at \(v\). The identity
\(\delta(U)=-U^2\) makes \(e_vs+U\) a corner involution.
The multiplicative factors become products of consecutive involutions,
so their vertex relations telescope. An explicitly constructed
involution of \(\Lambda_k^1(Q)\) gives the inverse comparison by a crossed
product with a group of order two. Thus the even part of \(D\) is
isomorphic to \(\Lambda_k^1(Q)\), and the two normal forms yield the two
module isomorphisms.

Sections~\ref{sec:definitions}--\ref{sec:inverse} construct these algebras
and the inverse maps. Section~\ref{sec:module-maps} proves
Theorem~\ref{thm:main}, gives a recursive formula for \(\Phi_L\), and
computes it for a one-loop quiver.

\section{Presentations and incidence notation}\label{sec:definitions}

Throughout the proof, \(k\) is a commutative ring with identity.
Write \(Q_0\) and \(Q_1\) for the finite sets of vertices and arrows of
\(Q\), and \(t(a),h(a)\) for the tail and head of an arrow \(a\).
Paths multiply from right to left. Thus an arrow \(a:u\to v\) belongs
to \(e_v(kQ)e_u\), where \(e_v\) is the trivial path at \(v\).
The unit is \(\sum_{v\in Q_0}e_v\).

Use \(b_a:v\to u\) for the reverse of \(a:u\to v\) in the additive
presentation. Let \(\mathcal R\) be the path algebra of the resulting
double. At each vertex \(v\), list the incoming and outgoing
incidences as \(1,\ldots,m_v\). A loop contributes two distinct
incidences. The list is indexed in reverse of the prescribed order of
the multiplicative product.
Associate to the \(j\)-th incidence the element
\[
 p_{v,j}=
 \begin{cases}
  ab_a,&\text{at the incoming incidence of }a\text{ at }v=h(a),\\
  -b_aa,&\text{at the outgoing incidence of }a\text{ at }v=t(a).
 \end{cases}
\]
Set
\begin{equation}\label{eq:add-prefixes}
 U_{v,0}=0,\qquad U_{v,j}=\sum_{\ell=1}^{j}p_{v,\ell},
 \qquad r_v=U_{v,m_v}.
\end{equation}
All these elements belong to \(e_v\mathcal R e_v\).
The additive preprojective algebra is
\[
 \Pi=\Pi_k(Q)=\mathcal R/(r_v:v\in Q_0).
\]

In the multiplicative presentation, denote the reverse of \(a\) by
\(c_a\). Let \(\mathcal L\) be the \(k\)-algebra obtained from this
doubled path algebra by adjoining two-sided inverses in the vertex
corners for
\[
 g_a=e_{h(a)}+ac_a,\qquad h_a=e_{t(a)}+c_aa.
\]
For example, the adjoined inverse of \(g_a\) is supported at \(h(a)\)
and satisfies \(g_ag_a^{-1}=g_a^{-1}g_a=e_{h(a)}\).
Consequently a homomorphism from the doubled path algebra extends to
\(\mathcal L\) exactly when the images of all \(g_a,h_a\) are invertible
in the corresponding corners.
Define
\[
 f_{v,j}=
 \begin{cases}
  g_a,&\text{at the incoming incidence of }a,\\
  h_a^{-1},&\text{at the outgoing incidence of }a,
 \end{cases}
 \qquad
 G_{v,0}=e_v,\quad G_{v,j}=f_{v,j}\cdots f_{v,1}.
\]
The multiplicative algebra is
\begin{equation}\label{eq:mult-presentation}
 \Lambda=\Lambda_k^1(Q)
   =\mathcal L/(G_{v,m_v}-e_v:v\in Q_0).
\end{equation}
For \(m_v=0\), the empty product is \(e_v\).
An inverse in a vertex corner will always be taken relative to that
corner's identity.

For every original arrow \(a\), let \(i_a\) be the index of its incoming
incidence at \(h(a)\), and \(o_a\) the index of its outgoing incidence
at \(t(a)\). For any indexed family \(X_{v,j}\), use the abbreviations
\begin{equation}\label{eq:incidence-shorthand}
 \begin{aligned}
 X_{a,\inn}^{-}&=X_{h(a),i_a-1},
 &X_{a,\inn}^{+}&=X_{h(a),i_a},\\
 X_{a,\out}^{-}&=X_{t(a),o_a-1},
 &X_{a,\out}^{+}&=X_{t(a),o_a}.
 \end{aligned}
\end{equation}
The labels \(\inn,\out\) distinguish the incidences even when \(a\)
is a loop. In particular,
\begin{equation}\label{eq:prefix-steps}
 \begin{aligned}
 U_{a,\inn}^{+}&=U_{a,\inn}^{-}+ab_a,
 &U_{a,\out}^{+}&=U_{a,\out}^{-}-b_aa,\\
 G_{a,\inn}^{+}&=g_aG_{a,\inn}^{-},
 &G_{a,\out}^{+}&=h_a^{-1}G_{a,\out}^{-}.
 \end{aligned}
\end{equation}

Sending every reverse arrow to zero and every original arrow to itself
defines an algebra homomorphism \(\Pi\to A=kQ\).
The same assignment defines \(\mathcal L\to A\), since \(g_a,h_a\)
map to their corner identities; it also sends every \(G_{v,m_v}\) to
\(e_v\), and hence defines \(\Lambda\to A\).
Both homomorphisms retract the canonical map from \(A\).
We therefore regard \(A\) as a specified subalgebra of both \(\Pi\)
and \(\Lambda\).

\section{A square-zero skew derivation}\label{sec:derivation}

Give each original arrow degree \(0\) and each reverse arrow \(b_a\)
degree \(1\). Let \(\sigma\) be the \(k\)-algebra automorphism of
\(\mathcal R\) which fixes \(e_v,a\) and sends \(b_a\) to \(-b_a\).
Thus \(\sigma^2=\id\), and \(\sigma\) acts by \((-1)^d\) on degree \(d\).

Define a \(k\)-linear \(\sigma\)-derivation by
\begin{equation}\label{eq:delta-generators}
 \begin{aligned}
 \delta(e_v)&=0,\\
 \delta(a)&=-U_{a,\inn}^{-}a+aU_{a,\out}^{+},\\
 \delta(b_a)&=-b_aU_{a,\inn}^{-}-U_{a,\out}^{-}b_a,
 \end{aligned}
 \qquad
 \delta(xy)=\delta(x)y+\sigma(x)\delta(y).
\end{equation}
Each arrow image has the same endpoints as that arrow. These formulas
therefore extend to the path algebra. Explicitly, for a path written as
the composable product \(x_1\cdots x_n\), its image is
\[
 \delta(x_1\cdots x_n)=
 \sum_{j=1}^{n}
 \sigma(x_1)\cdots\sigma(x_{j-1})
 \delta(x_j)x_{j+1}\cdots x_n.
\]
The endpoint condition also makes the skew Leibniz rule compatible with
zero products of noncomposable paths. The derivation increases degree
by one.

\begin{lemma}\label{lem:prefix-delta}
In \(\mathcal R\), for every vertex and every incidence prefix,
\[
 \delta(U_{v,j})=-U_{v,j}^2.
\]
Moreover,
\[
 \sigma\delta+\delta\sigma=0,\qquad \delta^2=0.
\]
Both \(\sigma\) and \(\delta\) descend to \(\Pi\).
\end{lemma}

\begin{proof}
Fix an arrow \(a\), write \(b=b_a\), and abbreviate
\[
 P=U_{a,\inn}^{-},\qquad
 B=U_{a,\out}^{-},\qquad
 C=U_{a,\out}^{+}=B-ba.
\]
Then \(\delta(a)=-Pa+aC\) and \(\delta(b)=-bP-Bb\).
For the incoming backtrack \(x=ab\), the skew Leibniz rule gives
\[
 \begin{aligned}
 \delta(x)
 &=(-Pa+aC)b+a(-bP-Bb)\\
 &=-Pab-abP+a(C-B)b\\
 &=-Px-xP-x^2.
 \end{aligned}
\]
For the outgoing backtrack \(y=ba\), it gives
\[
 \begin{aligned}
 \delta(y)
 &=(-bP-Bb)a-b(-Pa+aC)\\
 &=-Bba-baC\\
 &=-By-yB+y^2.
 \end{aligned}
\]
At an incoming incidence \(p=x\) the before and after prefixes are
\(P,P+x\). At an outgoing incidence \(p=-y\) they are \(B,B-y\).
Both calculations consequently have the form
\[
 \delta(p_{v,j})
  =-U_{v,j-1}p_{v,j}-p_{v,j}U_{v,j}
  =-\bigl(U_{v,j}^2-U_{v,j-1}^2\bigr).
\]
Summing over \(1,\ldots,j\) proves the prefix identity.

Since \(\delta\) increases degree by one, on every homogeneous element
\(\sigma\delta=-\delta\sigma\). The identity extends by linearity.
The prefixes \(P,B,C\) have degree one, so
\[
 \sigma(P)=-P,\quad\sigma(B)=-B,\quad\sigma(C)=-C,
 \qquad
 \delta(P)=-P^2,\quad\delta(B)=-B^2,\quad\delta(C)=-C^2.
\]
It follows that
\[
 \begin{aligned}
 \delta^2(a)
 &=P^2a+P\delta(a)+\delta(a)C-aC^2\\
 &=P^2a+P(-Pa+aC)+(-Pa+aC)C-aC^2=0,\\
 \delta^2(b)
 &=-\delta(b)P-bP^2+B^2b+B\delta(b)\\
 &=-(-bP-Bb)P-bP^2+B^2b+B(-bP-Bb)=0.
 \end{aligned}
\]
Also \(\delta^2(e_v)=0\).
For arbitrary \(x,y\in\mathcal R\), expanding the skew Leibniz rule
twice gives
\[
 \delta^2(xy)=
 \delta^2(x)y+
 \bigl(\sigma\delta(x)+\delta\sigma(x)\bigr)\delta(y)
 +\sigma^2(x)\delta^2(y)
 =\delta^2(x)y+x\delta^2(y).
\]
Thus \(\delta^2\) is a derivation which vanishes on the generators,
and is zero.

Let \(I=(r_v:v\in Q_0)\). The prefix identity and homogeneity give
\(\delta(r_v)=-r_v^2\) and \(\sigma(r_v)=-r_v\).
For \(x,y\in\mathcal R\),
\[
 \delta(xr_vy)=
 \delta(x)r_vy-\sigma(x)r_v^2y-\sigma(x)r_v\delta(y)\in I.
\]
Hence \(\delta(I)\subseteq I\); also \(\sigma(I)=I\).
The maps descend to \(\Pi\), retaining all the displayed identities.
\end{proof}

The homogeneous additive relations give the parity decomposition
\(\Pi=\Pi_{\ev}\oplus\Pi_{\odd}\).
Here the two summands consist of the even and odd reverse-arrow
degrees. This grading is defined over every \(k\), including
characteristic two.

\section{The rank-two extension}\label{sec:extension}

Adjoin a symbol \(s\) to \(\Pi\) and impose
\begin{equation}\label{eq:ore-relations}
 sx=\sigma(x)s+\delta(x)\quad(x\in\Pi),\qquad s^2=1.
\end{equation}
Denote the resulting \(k\)-algebra by \(D\).
In particular \(s\) commutes with every vertex idempotent.

\begin{lemma}\label{lem:normal-form}
Every element of \(D\) has a unique expression \(p+qs\) with
\(p,q\in\Pi\), and a unique expression \(u+sv\) with \(u,v\in\Pi\).
Giving \(s\) odd parity extends the grading of \(\Pi\) to \(D\), and
\[
 D_{\ev}=\Pi_{\ev}\oplus\Pi_{\odd}s
        =\Pi_{\ev}\oplus s\Pi_{\odd}.
\]
\end{lemma}

\begin{proof}
The relations \eqref{eq:ore-relations} move each occurrence of \(s\)
to the right of coefficients in \(\Pi\) and reduce \(s^2\) to \(1\).
They therefore express every element as \(p+qs\).

For uniqueness, consider the \(k\)-module \(M=\Pi\oplus\Pi\).
Let \(L_x(p,q)=(xp,xq)\), and define
\[
 T(p,q)=\bigl(\delta(p)+\sigma(q),\ \sigma(p)+\delta(q)\bigr).
\]
Lemma~\ref{lem:prefix-delta} implies
\[
 \begin{aligned}
 (T^2(p,q))_1
 &=\delta^2(p)+\delta\sigma(q)+\sigma^2(p)+\sigma\delta(q)=p,\\
 (T^2(p,q))_2
 &=\sigma\delta(p)+\sigma^2(q)+\delta\sigma(p)+\delta^2(q)=q.
 \end{aligned}
\]
For \(x\in\Pi\), the skew Leibniz rule also gives
\[
 \begin{aligned}
 TL_x(p,q)
 &=\bigl(\delta(x)p+\sigma(x)\delta(p)+\sigma(x)\sigma(q),\\
 &\hspace{31mm}
          \sigma(x)\sigma(p)+\delta(x)q+\sigma(x)\delta(q)\bigr)\\
 &=\bigl(L_{\sigma(x)}T+L_{\delta(x)}\bigr)(p,q).
 \end{aligned}
\]
Thus \(x\mapsto L_x\) and \(s\mapsto T\) define an action of \(D\) on
\(M\). The element \(p+qs\) sends \((1,0)\) to \((p,q)\).
Consequently \(p+qs=0\) implies \(p=q=0\).

Apply the Ore relation to \(\sigma(q)\):
\[
 s\sigma(q)=qs+\delta\sigma(q).
\]
Hence
\begin{equation}\label{eq:right-normal}
 p+qs=\bigl(p-\delta\sigma(q)\bigr)+s\sigma(q).
\end{equation}
The coefficient transformation
\((p,q)\mapsto(p-\delta\sigma(q),\sigma(q))\) is invertible; its inverse
sends \((u,v)\) to \((u+\delta(v),\sigma(v))\).
This proves the right normal form as well.

The relations \eqref{eq:ore-relations} are homogeneous for parity:
\(\sigma\) preserves parity, \(\delta\) reverses it, and \(s^2=1\)
has even parity. For a general \(x\), its Ore relation is the sum of the
relations on its two homogeneous components.
Uniqueness of the normal forms now identifies the even part exactly as
stated.
\end{proof}

For each vertex prefix define
\begin{equation}\label{eq:S-prefix}
 S_{v,j}=e_vs+U_{v,j}\in e_vDe_v.
\end{equation}
The element \(S_{v,j}\) is odd, and
\begin{equation}\label{eq:S-square}
 S_{v,j}^2
 =e_v+sU_{v,j}+U_{v,j}s+U_{v,j}^2
 =e_v+\delta(U_{v,j})+U_{v,j}^2=e_v.
\end{equation}
In \(\Pi\), the full additive prefix is zero. Therefore
\begin{equation}\label{eq:S-endpoints}
 S_{v,m_v}=S_{v,0}=e_vs.
\end{equation}

\begin{proposition}\label{prop:beta}
There is a \(k\)-algebra homomorphism
\(\beta:\Lambda\to D_{\ev}\) with
\[
 \beta(e_v)=e_v,\qquad
 \beta(a)=a,\qquad
 \beta(c_a)=b_aS_{a,\inn}^{-}.
\]
For every multiplicative prefix,
\[
 \beta(G_{v,j})=S_{v,j}s.
\]
\end{proposition}

\begin{proof}
The Ore relations on \(a,b_a\) can be written
\begin{equation}\label{eq:S-intertwine}
 S_{a,\inn}^{-}a=aS_{a,\out}^{+},
 \qquad
 S_{a,\out}^{-}b_a=-b_aS_{a,\inn}^{-}.
\end{equation}
Indeed, substituting \eqref{eq:delta-generators} into \(sa\) and
\(sb_a\) gives these identities after adding the appropriate prefixes.
The proposed image of \(c_a\) is even and has endpoints
\(t(a),h(a)\); thus the assignments define a homomorphism from the
free doubled path algebra into \(D_{\ev}\).

The steps in \eqref{eq:prefix-steps} give
\[
 S_{a,\inn}^{+}=S_{a,\inn}^{-}+ab_a,\qquad
 S_{a,\out}^{-}=S_{a,\out}^{+}+b_aa.
\]
Using \eqref{eq:S-square} and \eqref{eq:S-intertwine}, we obtain
\begin{equation}\label{eq:beta-units}
 \begin{aligned}
 \beta(g_a)
 &=e_{h(a)}+ab_aS_{a,\inn}^{-}
   =S_{a,\inn}^{+}S_{a,\inn}^{-},\\
 \beta(h_a)
 &=e_{t(a)}+b_aS_{a,\inn}^{-}a
   =e_{t(a)}+b_aaS_{a,\out}^{+}
   =S_{a,\out}^{-}S_{a,\out}^{+}.
 \end{aligned}
\end{equation}
Both images are invertible in their corners. Their inverses are,
respectively, \(S_{a,\inn}^{-}S_{a,\inn}^{+}\) and
\(S_{a,\out}^{+}S_{a,\out}^{-}\).
The homomorphism therefore extends to \(\mathcal L\).

At either kind of incidence, including an outgoing incidence whose
factor is \(h_a^{-1}\), the image is
\begin{equation}\label{eq:beta-factor}
 \beta(f_{v,j})=S_{v,j}S_{v,j-1}.
\end{equation}
Multiplying in the prescribed order gives
\[
 \begin{aligned}
 \beta(G_{v,j})
 &=(S_{v,j}S_{v,j-1})
   (S_{v,j-1}S_{v,j-2})\cdots(S_{v,1}S_{v,0})\\
 &=S_{v,j}S_{v,0}=S_{v,j}s.
 \end{aligned}
\]
For \(j=m_v\), equation \eqref{eq:S-endpoints} makes this product
\(e_v\). Thus every relation in \eqref{eq:mult-presentation} is
satisfied, and the map descends to \(\Lambda\).
\end{proof}

\section{An involution of the multiplicative algebra}\label{sec:tau}

All \(G_{v,j}\) are invertible in their corners of \(\mathcal L\).
We first construct an automorphism of this localized algebra.

\begin{proposition}\label{prop:tau}
The assignments
\begin{equation}\label{eq:tau-arrows}
 \begin{aligned}
 \tau(e_v)&=e_v,\\
 \tau(a)&=(G_{a,\inn}^{-})^{-1}aG_{a,\out}^{+},\\
 \tau(c_a)&=-(G_{a,\out}^{-})^{-1}c_aG_{a,\inn}^{-}
 \end{aligned}
\end{equation}
define an involutive \(k\)-algebra automorphism of \(\mathcal L\).
It satisfies
\begin{equation}\label{eq:tau-prefix}
 \tau(G_{v,j})=G_{v,j}^{-1}
\end{equation}
and induces an involutive automorphism, also denoted \(\tau\), of
\(\Lambda\).
\end{proposition}

\begin{proof}
Fix \(a\), and abbreviate \(c=c_a\), \(g=e_{h(a)}+ac\),
\(h=e_{t(a)}+ca\).
The identities \(ga=ah\) and \(cg=hc\) show that
\[
 g(e_{h(a)}-ah^{-1}c)
 =(e_{h(a)}-ah^{-1}c)g=e_{h(a)}.
\]
Thus
\begin{equation}\label{eq:rectangular-inverse}
 e_{h(a)}-ah^{-1}c=g^{-1},\qquad
 e_{t(a)}-cah^{-1}=h^{-1}.
\end{equation}

The proposed arrow images in \eqref{eq:tau-arrows} respect all endpoints.
Their products, using
\(G_{a,\out}^{+}=h^{-1}G_{a,\out}^{-}\), satisfy
\begin{equation}\label{eq:tau-units}
 \begin{aligned}
 e_{h(a)}+\tau(a)\tau(c)
 &=(G_{a,\inn}^{-})^{-1}
       (e_{h(a)}-ah^{-1}c)G_{a,\inn}^{-}\\
 &=(G_{a,\inn}^{-})^{-1}g^{-1}G_{a,\inn}^{-},\\
 e_{t(a)}+\tau(c)\tau(a)
 &=(G_{a,\out}^{-})^{-1}
       (e_{t(a)}-cah^{-1})G_{a,\out}^{-}\\
 &=(G_{a,\out}^{-})^{-1}h^{-1}G_{a,\out}^{-}.
 \end{aligned}
\end{equation}
They are units. The generator assignments therefore extend to a
homomorphism \(\tau:\mathcal L\to\mathcal L\).

For an incoming incidence the first identity in
\eqref{eq:tau-units} gives the image of its factor. For an outgoing
incidence take the inverse in the second identity. In both cases,
\[
 \tau(f_{v,j})
   =G_{v,j-1}^{-1}f_{v,j}^{-1}G_{v,j-1}.
\]
Starting from \(\tau(G_{v,0})=e_v\), induction gives
\[
 \begin{aligned}
 \tau(G_{v,j})
 &=\tau(f_{v,j})\tau(G_{v,j-1})\\
 &=G_{v,j-1}^{-1}f_{v,j}^{-1}
      G_{v,j-1}G_{v,j-1}^{-1}\\
 &=G_{v,j-1}^{-1}f_{v,j}^{-1}=G_{v,j}^{-1}.
 \end{aligned}
\]
This proves \eqref{eq:tau-prefix} with the given noncommutative order.
Applying it to \eqref{eq:tau-arrows} yields
\[
 \begin{aligned}
 \tau^2(a)
 &=G_{a,\inn}^{-}
     \bigl((G_{a,\inn}^{-})^{-1}aG_{a,\out}^{+}\bigr)
       (G_{a,\out}^{+})^{-1}=a,\\
 \tau^2(c_a)
 &=-G_{a,\out}^{-}
     \bigl(-(G_{a,\out}^{-})^{-1}c_aG_{a,\inn}^{-}\bigr)
       (G_{a,\inn}^{-})^{-1}=c_a.
 \end{aligned}
\]
The square also fixes every vertex idempotent. A homomorphism fixing a
unit fixes its inverse, so \(\tau^2=\id\) on all of \(\mathcal L\).

Finally,
\[
 \tau(G_{v,m_v}-e_v)
 =G_{v,m_v}^{-1}-e_v
 =-G_{v,m_v}^{-1}(G_{v,m_v}-e_v).
\]
Thus \(\tau\) preserves the ideal of multiplicative relations.
Its square is the identity, so the induced map on \(\Lambda\) is an
involutive automorphism.
\end{proof}

\section{Inverse algebra maps}\label{sec:inverse}

Let \(C_2\) be the cyclic group of order two and form the crossed
product \(C=\Lambda\rtimes_\tau C_2\).
Explicitly, \(C=\Lambda\oplus\Lambda t\) as a \(k\)-module, and
\begin{equation}\label{eq:crossed-product}
 (\lambda+\mu t)(\lambda'+\mu't)
  =\lambda\lambda'+\mu\tau(\mu')
    +\bigl(\lambda\mu'+\mu\tau(\lambda')\bigr)t.
\end{equation}
Equivalently, \(t^2=1\) and \(t\lambda=\tau(\lambda)t\).
Associativity follows directly from
\[
 (\lambda t^i)(\mu t^j)=\lambda\tau^i(\mu)t^{i+j},
 \qquad i,j\in\mathbb Z/2\mathbb Z,
\]
since \(\tau\) is an automorphism with square the identity.
Give all of \(\Lambda\) even parity and \(t\) odd parity, so that
\(C_{\ev}=\Lambda\).
In each vertex corner put
\[
 T_{v,j}=G_{v,j}t.
\]
Proposition~\ref{prop:tau} gives
\begin{equation}\label{eq:T-square}
 T_{v,j}^2=G_{v,j}\tau(G_{v,j})=e_v,\qquad
 T_{v,m_v}=T_{v,0}=e_vt.
\end{equation}

\begin{lemma}\label{lem:T-intertwine}
For every original arrow \(a\),
\[
 T_{a,\inn}^{-}a=aT_{a,\out}^{+},
 \qquad T_{a,\out}^{-}c_a=-c_aT_{a,\inn}^{-}.
\]
\end{lemma}

\begin{proof}
Use \(t\lambda=\tau(\lambda)t\) and
\eqref{eq:tau-arrows}:
\[
 \begin{aligned}
 T_{a,\inn}^{-}a
 &=G_{a,\inn}^{-}\tau(a)t
   =aG_{a,\out}^{+}t=aT_{a,\out}^{+},\\
 T_{a,\out}^{-}c_a
 &=G_{a,\out}^{-}\tau(c_a)t
   =-c_aG_{a,\inn}^{-}t=-c_aT_{a,\inn}^{-}.
 \end{aligned}
\]
\end{proof}

\begin{proposition}\label{prop:alpha}
There is a graded \(k\)-algebra homomorphism \(\alpha:D\to C\) given by
\[
 \alpha(e_v)=e_v,\quad \alpha(a)=a,\quad
 \alpha(b_a)=c_aT_{a,\inn}^{-},\quad \alpha(s)=t.
\]
For every prefix it satisfies
\[
 \alpha(U_{v,j})=T_{v,j}-e_vt,\qquad
 \alpha(S_{v,j})=T_{v,j}.
\]
\end{proposition}

\begin{proof}
Set \(\widehat b_a=c_aT_{a,\inn}^{-}\).
These are odd elements with the required endpoints.
At an incoming incidence, the image of its additive term is
\[
 a\widehat b_a
   =ac_aG_{a,\inn}^{-}t
   =(g_a-e_{h(a)})G_{a,\inn}^{-}t
   =T_{a,\inn}^{+}-T_{a,\inn}^{-}.
\]
At an outgoing incidence, Lemma~\ref{lem:T-intertwine} gives
\[
 \begin{aligned}
 -\widehat b_aa
 &=-c_aT_{a,\inn}^{-}a
   =-c_aaT_{a,\out}^{+}\\
 &=-(h_a-e_{t(a)})G_{a,\out}^{+}t
   =T_{a,\out}^{+}-T_{a,\out}^{-},
 \end{aligned}
\]
where \(h_aG_{a,\out}^{+}=G_{a,\out}^{-}\).
Thus every signed additive term at position \(j\) maps to
\(T_{v,j}-T_{v,j-1}\).
Each full additive relation telescopes to
\(T_{v,m_v}-T_{v,0}=0\).
The assignments define a graded homomorphism \(\Pi\to C\), and partial
telescoping proves the asserted formula for \(U_{v,j}\).

It remains to verify the relations involving \(s\).
The first identity of Lemma~\ref{lem:T-intertwine}, after substituting
\(T=e t+\alpha(U)\), gives
\[
 ta=at-\alpha(U_{a,\inn}^{-})a
         +a\alpha(U_{a,\out}^{+})
    =at+\alpha(\delta(a)).
\]
For the reverse arrow, use \eqref{eq:T-square} and the second identity
of that lemma:
\[
 T_{a,\out}^{-}\widehat b_a
 =T_{a,\out}^{-}c_aT_{a,\inn}^{-}
 =-c_a
 =-\widehat b_aT_{a,\inn}^{-}.
\]
Expanding both sides yields
\[
 t\widehat b_a
 =-\widehat b_at-\widehat b_a\alpha(U_{a,\inn}^{-})
                   -\alpha(U_{a,\out}^{-})\widehat b_a
 =-\widehat b_at+\alpha(\delta(b_a)).
\]
The vertex relation is \(te_v=e_vt\).
These equalities give
\(t\alpha(x)=\alpha(\sigma(x))t+\alpha(\delta(x))\)
on the arrow and vertex generators. If it holds for \(x,y\), then
\[
 \begin{aligned}
 t\alpha(xy)
 &=\bigl(\alpha(\sigma(x))t+\alpha(\delta(x))\bigr)\alpha(y)\\
 &=\alpha(\sigma(x)\sigma(y))t+
   \alpha\bigl(\sigma(x)\delta(y)+\delta(x)y\bigr)\\
 &=\alpha(\sigma(xy))t+\alpha(\delta(xy)).
 \end{aligned}
\]
It consequently holds on all of \(\Pi\).
Together with \(t^2=1\), this extends the homomorphism to \(D\) by
\(s\mapsto t\). The formula for \(S_{v,j}\) follows from its definition.
\end{proof}

\begin{proposition}\label{prop:inverse}
The homomorphism \(\beta:\Lambda\to D_{\ev}\) extends by \(t\mapsto s\)
to a graded algebra homomorphism
\(\gamma:C\to D\). The maps \(\alpha,\gamma\) are inverse isomorphisms.
In particular,
\[
 \alpha|_{D_{\ev}}:D_{\ev}\xrightarrow{\;\sim\;}\Lambda
\]
is an algebra isomorphism which fixes \(A\).
\end{proposition}

\begin{proof}
We verify that \(s\beta(\lambda)s=\beta(\tau(\lambda))\).
For a vertex idempotent this follows from \(se_v=e_vs\).
By Proposition~\ref{prop:beta},
\(\beta(G_{v,j})=S_{v,j}s\), whose corner inverse is \(sS_{v,j}\).
Hence \eqref{eq:tau-arrows} gives
\[
 \begin{aligned}
 \beta(\tau(a))
 &=sS_{a,\inn}^{-}aS_{a,\out}^{+}s\\
 &=sa(S_{a,\out}^{+})^2s=sas,
 \end{aligned}
\]
where we used \eqref{eq:S-intertwine}.
For the reverse arrow, those same identities give
\[
 \begin{aligned}
 \beta(\tau(c_a))
 &=-sS_{a,\out}^{-}
       (b_aS_{a,\inn}^{-})(S_{a,\inn}^{-}s)\\
 &=-sS_{a,\out}^{-}b_as\\
 &=sb_aS_{a,\inn}^{-}s=s\beta(c_a)s.
 \end{aligned}
\]
Both \(\lambda\mapsto s\beta(\lambda)s\) and \(\beta\circ\tau\) are
algebra homomorphisms on \(\Lambda\), and the equality on units extends to
their inverses. It follows that the crossed-product relations hold.
Formula \eqref{eq:crossed-product} therefore defines the required
homomorphism \(\gamma\).

The composite \(\gamma\alpha\) fixes \(e_v,a,s\).
Using \(\gamma(T_{v,j})=\beta(G_{v,j})s=S_{v,j}\), it also fixes each
additive reverse arrow:
\[
 \gamma\alpha(b_a)
  =\gamma(c_aT_{a,\inn}^{-})
  =(b_aS_{a,\inn}^{-})S_{a,\inn}^{-}=b_a.
\]
Thus \(\gamma\alpha=\id_D\).
The composite \(\alpha\gamma\) fixes \(e_v,a,t\), and
\[
 \alpha\gamma(c_a)
  =\alpha(b_aS_{a,\inn}^{-})
  =(c_aT_{a,\inn}^{-})T_{a,\inn}^{-}=c_a.
\]
It then fixes \(g_a,h_a\) and their inverses, and hence all of \(C\).
This proves \(\alpha\gamma=\id_C\).
The homomorphisms preserve parity, and \(C_{\ev}=\Lambda\), which
proves the last assertion.
\end{proof}

\section{The module isomorphisms}\label{sec:module-maps}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Since every element of \(A\) is even, left and right multiplication
by \(A\) preserve \(\Pi_{\ev}\) and \(\Pi_{\odd}\).
Lemma~\ref{lem:normal-form} gives two \(k\)-linear bijections
\[
 \begin{aligned}
 \iota_L:\Pi&\longrightarrow D_{\ev},
 &\iota_L(x_0+x_1)&=x_0+x_1s,\\
 \iota_R:\Pi&\longrightarrow D_{\ev},
 &\iota_R(x_0+x_1)&=x_0+sx_1,
 \end{aligned}
 \qquad x_0\in\Pi_{\ev},\quad x_1\in\Pi_{\odd}.
\]
For \(u\in A\), uniqueness of the parity decomposition gives
\[
 \iota_L(u(x_0+x_1))
   =ux_0+ux_1s=u\iota_L(x_0+x_1)
\]
and
\[
 \iota_R((x_0+x_1)u)
   =x_0u+sx_1u=\iota_R(x_0+x_1)u.
\]
Thus \(\iota_L\) is left \(A\)-linear and \(\iota_R\) is right
\(A\)-linear. Both restrict to the identity on \(A\).

By Proposition~\ref{prop:inverse}, the algebra isomorphism
\(\alpha|_{D_{\ev}}:D_{\ev}\to\Lambda\) fixes \(A\).
The composites
\begin{equation}\label{eq:module-maps}
 \Phi_L=\alpha|_{D_{\ev}}\circ\iota_L,\qquad
 \Phi_R=\alpha|_{D_{\ev}}\circ\iota_R
\end{equation}
have the stated module linearity, are bijective, and fix \(A\)
pointwise.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:shaw}]
For the stated \(k,Q\), the classical preprojective decomposition gives
\[
 {}_A\Pi_k(Q)\cong\bigoplus_{M\in\mathcal P_L(A)}M,\qquad
 \Pi_k(Q)_A\cong\bigoplus_{N\in\mathcal P_R(A)}N;
\]
see \cite{Ringel1998} and \cite[Theorem~1.3.4]{Shaw2005}.
Compose the first isomorphism with \(\Phi_L^{-1}\) and the second
with \(\Phi_R^{-1}\). These give the two asserted decompositions of
\(\Lambda_k^1(Q)\).
\end{proof}

\subsection{Finite formulas for the maps}

For a doubled path \(w\), let \(\epsilon(w)\in\{0,1\}\) be the number
of reverse arrows modulo two.
Define \(F\) on doubled paths by the following recursion, and extend
it \(k\)-linearly to \(\mathcal R\):
\begin{equation}\label{eq:recursion}
 \begin{aligned}
 F(e_v)&=e_v,\\
 F(aw)&=aF(w),\\
 F(b_aw)&=c_aG_{a,\inn}^{-}\tau(F(w)).
 \end{aligned}
\end{equation}
The last two expressions apply whenever the indicated product is
composable. Each step removes the leftmost arrow of the input path.
All the prefixes and their inverses are finite products in
\(\mathcal L\), so this computes a finite expression in \(\Lambda\).

\begin{proposition}\label{prop:recursion}
The map \(F\) descends to \(\Pi\), and its induced map is \(\Phi_L\).
For \(\lambda\in\Lambda\), write the unique normal forms of
\(\gamma(\lambda)\in D_{\ev}\) as
\[
 \gamma(\lambda)=p+qs=u+sv,
 \qquad p,u\in\Pi_{\ev},\quad q,v\in\Pi_{\odd}.
\]
Then
\[
 \Phi_L^{-1}(\lambda)=p+q,\qquad
 \Phi_R^{-1}(\lambda)=u+v.
\]
\end{proposition}

\begin{proof}
The assignments in Proposition~\ref{prop:alpha} satisfy
\[
 \alpha(a)=a,\qquad
 \alpha(b_a)=c_aG_{a,\inn}^{-}t.
\]
We prove by induction on path length that
\begin{equation}\label{eq:parity-recursion}
 \alpha(w)=F(w)t^{\epsilon(w)}.
\end{equation}
It holds for each \(e_v\). If it holds for \(w\), then
\[
 \alpha(aw)=aF(w)t^{\epsilon(w)}=F(aw)t^{\epsilon(aw)}.
\]
For a reverse arrow, the crossed-product relation gives
\[
 \begin{aligned}
 \alpha(b_aw)
 &=c_aG_{a,\inn}^{-}tF(w)t^{\epsilon(w)}\\
 &=c_aG_{a,\inn}^{-}\tau(F(w))t^{1+\epsilon(w)}
   =F(b_aw)t^{\epsilon(b_aw)}.
 \end{aligned}
\]
This proves \eqref{eq:parity-recursion}.
The additive relation ideal is homogeneous for parity.
For any element \(z\) of that ideal with parity \(\epsilon\), equation
\eqref{eq:parity-recursion} and the well-defined homomorphism
\(\Pi\to C\) give \(F(z)t^\epsilon=0\). Right multiplication by
the unit \(t^\epsilon\) gives \(F(z)=0\). Decomposing an arbitrary
element of the ideal into its two parity components proves that
\(F\) descends to \(\Pi\).

For a path \(w\), the first map in \eqref{eq:module-maps} sends \(w\)
to \(\alpha(w s^{\epsilon(w)})\). By
\eqref{eq:parity-recursion} this is \(F(w)\).
Thus the descended map is \(\Phi_L\).
The inverse formulas are the inverses of the two normal-form
bijections followed by \(\gamma|_\Lambda\).
\end{proof}

\subsection{A one-loop example}

Let \(Q\) have one vertex and one original loop \(a\).
Write \(b\) and \(c\) for its additive and multiplicative reverse
arrows, and omit the arrow subscript from the prefixes.
Choose the incoming incidence first in the indexed list.
Then the additive relation is \(ab-ba=0\), and
\[
 \Pi=k[a,b].
\]
The multiplicative relation is
\((1+ca)^{-1}(1+ac)=1\). Multiplication on the left by
\(1+ca\) makes it \(ac=ca\). Thus
\[
 \Lambda=k[a,c,(1+ac)^{-1}].
\]
In the notation of Section~\ref{sec:definitions},
\[
 G_{\inn}^{-}=1,\qquad
 G_{\inn}^{+}=1+ac,\qquad
 G_{\out}^{-}=1+ac,\qquad
 G_{\out}^{+}=1.
\]
Consequently
\[
 \tau(a)=a,\qquad
 \tau(c)=-\frac{c}{1+ac}.
\]
Equation \eqref{eq:recursion} gives \(F(1)=1\), \(F(b)=c\), and,
for every \(m\geq0\),
\[
 \begin{aligned}
 F(b^{m+2})
 &=c\,\tau\bigl(c\,\tau(F(b^m))\bigr)\\
 &=c\,\tau(c)F(b^m)
   =-\frac{c^2}{1+ac}F(b^m).
 \end{aligned}
\]
It follows that
\[
 \Phi_L(b^{2n})=(-1)^n\frac{c^{2n}}{(1+ac)^n},
 \qquad
 \Phi_L(b^{2n+1})=(-1)^n\frac{c^{2n+1}}{(1+ac)^n},
 \quad n\geq0.
\]
Since \(1,b,b^2,\ldots\) is a \(k[a]\)-basis of \(\Pi\), the elements
in these two families form a \(k[a]\)-basis of \(\Lambda\).
These formulas hold over every commutative base ring.

\endgroup

\clearpage
\part{Bongartz's virtual degeneration question (1996)}
\begingroup
\PartContents{bongartztoc}
\setlist{itemsep=3pt,topsep=5pt}
\let\label\FDLabel
\let\ref\FDRef
\section{Introduction}\label{sec:intro}

Let $k$ be an algebraically closed field and let $\Lambda$ be a
finite-dimensional unital $k$-algebra. The variety of $d$-dimensional
left $\Lambda$-modules consists of the unital algebra homomorphisms
$\Lambda\to\End_k(k^d)$. The group $\GL_d(k)$ acts by change of basis.
For modules $M,N$ of dimension $d$, write $M\degle N$ if the point
representing $N$ belongs to the Zariski closure of the orbit of $M$.
Write $M\virtle N$ if there is a finite-dimensional $\Lambda$-module
$Z$ with
\begin{equation}\label{eq:virtual-definition}
 M\oplus Z\degle N\oplus Z.
\end{equation}
The Hom order $M\homle N$ means that
\begin{equation}\label{eq:hom-definition}
 \dim_k\Hom_\Lambda(M,X)\leq\dim_k\Hom_\Lambda(N,X)
\end{equation}
for every finite-dimensional $\Lambda$-module $X$.
The dimension of a Hom space is upper semicontinuous on a module
variety: its elements solve a finite system of linear equations whose
coefficients depend polynomially on the module. Additivity of Hom
under direct sums then gives
\begin{equation}\label{eq:order-chain}
 M\degle N\quad\Longrightarrow\quad M\virtle N
 \quad\Longrightarrow\quad M\homle N.
\end{equation}

Riedtmann introduced virtual degeneration in her study of
representations of quivers with relations \cite{Riedtmann1986}.
For algebras of finite representation type, she proved that the Hom
inequalities imply virtual degeneration. Her proof realizes the
Hom-dimension defect through short exact sequences. In
\cite[Remark~2.4, p.~282]{Riedtmann1986}, following a suggestion
of Lenzing, she asks whether a nonnegative difference of dimension
functions of finitely presented contravariant functors, vanishing on projectives,
is itself the dimension function of a finitely presented functor.
She explains that an affirmative answer would imply equality of
the Hom and virtual degeneration orders in general.
The same paper records
Carlson's example in which a common summand produces a degeneration
that is unavailable before stabilization.

Bongartz proved that the Hom order characterizes degeneration for
representations of acyclic extended Dynkin quivers
\cite{Bongartz1995}. His 1996 paper
\cite{Bongartz1996} develops cancellation and extension methods and
establishes positive results for representation-directed algebras.
The general question attributed to \cite[Section~1]{Bongartz1996} is
recorded in Schr\"oer's atlas \cite[Question~15.8, p.~296]{Schroer2023}:
do the virtual degeneration order and the Hom order coincide?
The ambient hypotheses are an algebraically closed field, a
finite-dimensional algebra, and modules of the same dimension.
The stabilizing module in \eqref{eq:virtual-definition} ranges over
all finite-dimensional modules.

Zwara proved that the Hom order characterizes ordinary
degeneration for every representation-finite algebra
\cite{Zwara1999}; see also \cite[Theorem~15.10]{Schroer2023}.
He subsequently established the general exact-sequence criterion
\cite[Theorem~1]{Zwara2000}:
\begin{equation}\label{eq:rz-intro}
 M\degle N
 \quad\Longleftrightarrow\quad
 \text{there exists }W\text{ with }
 0\longrightarrow W\longrightarrow W\oplus M
   \longrightarrow N\longrightarrow0.
\end{equation}
Here $W$ is a finite-dimensional $\Lambda$-module and the
displayed sequence is exact.
The converse direction in this criterion is due to Riedtmann
\cite[Section~3.4]{Riedtmann1986}.

Smal\o{} and Valenta developed descriptions in terms of finitely
presented functors \cite{SmaloValenta2006}. The corresponding
characterization of virtual degeneration by a functor realizing a
Hom-dimension defect is recalled by Nornes and Oppermann
\cite[Proposition~2]{NornesOppermann2017}, who also study its
behavior on submodules and composition series.
More recently, Derksen, Klep, Makam, and Vol\v{c}i\v{c}
\cite[Section~6]{DKMV2023} relate Hom inequalities to ranks of
linear matrix pencils. Their discussion again formulates the
general virtual-degeneration question.

We give a negative answer using the three-arrow Kronecker quiver.
Let $Q$ have vertices $0,1$ and arrows $a_0,a_1,a_2:0\to1$.
Let $e_0,e_1$ be the trivial paths at the two vertices.
We use the path multiplication convention
$a_i=e_1a_ie_0$, so left $kQ$-modules are triples of linear maps
from the vertex-$0$ space to the vertex-$1$ space.
For such a module $V$, write $V_i=e_iV$ and
$V(a_j):V_0\to V_1$ for the action of $a_j$; its dimension
vector is $\underline{\dim}\,V=(\dim_k V_0,\dim_k V_1)$.
The algebra $kQ$ has basis $e_0,e_1,a_0,a_1,a_2$ and dimension five.

\begin{theorem}\label{thm:main}
Let $\Lambda=\mathbb C Q$. There are finite-dimensional left
$\Lambda$-modules $M,N$, each of dimension vector $(12,18)$, such that
\begin{equation}\label{eq:main-square}
 M^{\oplus2}\degle N^{\oplus2},
\end{equation}
whereas, for every finite-dimensional $\Lambda$-module $Z$,
\begin{equation}\label{eq:main-novirtual}
 M\oplus Z\not\leq_{\mathrm{deg}}N\oplus Z.
\end{equation}
For every finite-dimensional $\Lambda$-module $X$, both inequalities
\begin{align}
 \dim_{\mathbb C}\Hom_\Lambda(M,X)
 &\leq\dim_{\mathbb C}\Hom_\Lambda(N,X),\label{eq:main-hom-out}\\
 \dim_{\mathbb C}\Hom_\Lambda(X,M)
 &\leq\dim_{\mathbb C}\Hom_\Lambda(X,N)\label{eq:main-hom-in}
\end{align}
hold. In particular, $M\homle N$ and $M\not\leq_{\mathrm{virt}}N$.
The arrow matrices of $M$ and $N$ can be chosen with integer entries.
\end{theorem}

The construction starts with line bundles $\cA,\cD$ of degrees $-3,3$
on an elliptic curve $E$ with structure sheaf $\OO$.
Their product $\cL=\cA\otimes\cD$ is a
nontrivial line bundle of order two. Explicit matrices give a short
exact sequence
\[
 0\longrightarrow\cA^{\oplus2}\longrightarrow\OO^{\oplus4}
 \longrightarrow\cD^{\oplus2}\longrightarrow0.
\]
The bundle $\cT=\cD^{\otimes2}\oplus\cD^{\otimes3}$ has endomorphism
algebra $\Lambda$. Applying $\Hom_E(-,\cT)$ to this sequence
produces the modules in Theorem~\ref{thm:main} and proves their Hom
inequalities. A direct reconstruction calculation recovers
$\cA,\OO,\cD$ by applying a sheaf-valued Hom functor to the resulting
modules. If a common summand yielded a degeneration, the exact
sequence \eqref{eq:rz-intro} would then force $\cL$ to be trivial.

Encoding coherent sheaves by section multiplication in Kronecker
modules has a general precedent in the work of \'Alvarez-C\'onsul
and King \cite{AlvarezConsulKing2007}. Here the required
reconstruction is proved for the three specified line bundles by a
basepoint-free pencil calculation. Section~\ref{sec:det}
establishes the determinant obstruction, Sections~\ref{sec:curve}--\ref{sec:reconstruct}
prove Theorem~\ref{thm:main}, and Section~\ref{sec:matrices} and the
appendix give the finite matrices and their exact verification code.

\section{A determinant obstruction to virtual degeneration}\label{sec:det}

Let $C$ be a smooth projective integral curve over an algebraically
closed field $k$. For a vector bundle $\mathcal F$ of rank $r$, its
determinant is $\det\mathcal F=\bigwedge^r\mathcal F$, with
$\det0=\mathcal O_C$, and its degree is $\deg\det\mathcal F$.
Determinants multiply in a short exact sequence of vector bundles;
degrees therefore add. If $\mathcal F'\hookrightarrow\mathcal F$ is an
inclusion of vector bundles of the same rank, its quotient is a
torsion sheaf of finite length, and
\begin{equation}\label{eq:length-degree}
 \deg\mathcal F-\deg\mathcal F'
 =\sum_{t\in C}\ell_{\mathcal O_{C,t}}
       \bigl((\mathcal F/\mathcal F')_t\bigr).
\end{equation}
Here $\ell_R$ denotes module length over $R$, and the sum is
over closed points.
Indeed, the local ring at a closed point is a discrete valuation
ring. In suitable local bases the inclusion has diagonal entries
$\pi^{n_1},\ldots,\pi^{n_r}$, with $n_i\geq0$ and $\pi$ a
uniformizer. The quotient length and the order of its determinant
are both $\sum_i n_i$. Summing over the finitely many points in the
support gives \eqref{eq:length-degree}.

Suppose that $\mathcal T$ is a vector bundle on $C$ equipped with a
unital $k$-algebra homomorphism
$\Lambda\to\End_C(\mathcal T)$, where $\Lambda$ is finite-dimensional.
For a finite-dimensional left $\Lambda$-module $V$, define
\begin{equation}\label{eq:Phi}
 \Phi(V)=
 \sHom_{\Lambda\otimes_k\mathcal O_C}
       (V\otimes_k\mathcal O_C,\mathcal T).
\end{equation}
This is the sheaf of $\Lambda$-linear maps. It is the kernel of a
finite system of $\Lambda$-linearity equations in
$V^*\otimes_k\mathcal T$, where $V^*=\Hom_k(V,k)$.
It is consequently coherent and torsion-free. A finite torsion-free
module over a discrete valuation ring is free, so $\Phi(V)$ is a
vector bundle. The functor $\Phi$ is additive and contravariant left
exact, since tensoring over $k$ is exact and sheaf Hom is left exact.

\begin{proposition}\label{prop:det-obstruction}
Let $M,N$ be finite-dimensional $\Lambda$-modules of the same
dimension. Suppose that
\[
 \rk\Phi(M)=\rk\Phi(N),\qquad
 \deg\Phi(M)=\deg\Phi(N).
\]
If $M\virtle N$, then
\[
 \det\Phi(M)\simeq\det\Phi(N).
\]
\end{proposition}

\begin{proof}
Choose a finite-dimensional $Z$ satisfying
$M\oplus Z\degle N\oplus Z$.
By \cite[Theorem~1(3)]{Zwara2000}, there is a finite-dimensional
module $W$ and a short exact sequence
\[
 0\longrightarrow W\longrightarrow W\oplus M\oplus Z
 \longrightarrow N\oplus Z\longrightarrow0.
\]
Applying \eqref{eq:Phi} gives
\begin{equation}\label{eq:Phi-exact}
 0\longrightarrow\Phi(N)\oplus\Phi(Z)
 \longrightarrow\Phi(W)\oplus\Phi(M)\oplus\Phi(Z)
 \longrightarrow\Phi(W).
\end{equation}
Let $\mathcal I$ be the image of the last map. As a coherent
subsheaf of the vector bundle $\Phi(W)$, it is torsion-free and
locally free. The short exact sequence ending in $\mathcal I$
and the assumed equality of ranks give
\[
 \rk\mathcal I=\rk\Phi(W)+\rk\Phi(M)-\rk\Phi(N)
 =\rk\Phi(W).
\]
Additivity of degrees in the same sequence gives
\[
 \deg\mathcal I=\deg\Phi(W)+\deg\Phi(M)-\deg\Phi(N)
 =\deg\Phi(W).
\]
Equation~\eqref{eq:length-degree}, applied to
$\mathcal I\hookrightarrow\Phi(W)$, shows that the quotient has
length zero. Thus $\mathcal I=\Phi(W)$ and
\eqref{eq:Phi-exact} ends in a surjection.

Taking determinants of this short exact sequence yields
\begin{align*}
 &\det\Phi(W)\otimes\det\Phi(M)\otimes\det\Phi(Z)\\
 &\hspace{18mm}\simeq
 \det\Phi(N)\otimes\det\Phi(Z)\otimes\det\Phi(W).
\end{align*}
Tensoring with the inverses of the two common determinant line
bundles proves the assertion.
\end{proof}

\section{An exact sequence on an elliptic curve}\label{sec:curve}

From now on the ground field is $\mathbb C$. Let $E$ be the smooth
projective plane cubic
\begin{equation}\label{eq:curve}
 Y^2Z=X(X-Z)(X-2Z).
\end{equation}
On $Z\ne0$, put $x=X/Z$ and $y=Y/Z$, so that
$y^2=x(x-1)(x-2)$. Denote the points
\[
 p=[0:1:0],\qquad q=(0,0),\qquad r_1=(1,0),\qquad r_2=(2,0).
\]
In $\mathbb C(x)$, the function $x(x-1)(x-2)$ has valuation
one at $x=0$, so it is not a square. Thus
$y^2-x(x-1)(x-2)$ is irreducible over $\mathbb C(x)$,
and the affine curve and its projective closure $E$ are integral.
The affine curve is smooth because the roots $0,1,2$ of the cubic
polynomial are distinct. The only point at infinity is $p$; the
partial derivative with respect to $Z$ of
$Y^2Z-X(X-Z)(X-2Z)$ equals $1$ there. Thus the projective curve
is smooth. A smooth plane cubic has genus one and trivial
canonical bundle, by the adjunction formula.

For a divisor $B$ on $E$, the line bundle $\OO(B)$ has global
sections given by rational functions $f$ with
$\divisor(f)+B\geq0$, together with zero. For a vector bundle
$\mathcal F$, write $\mathcal F(B)=\mathcal F\otimes\OO(B)$.

The line-bundle consequences of Riemann--Roch and
Serre duality used below are
\begin{equation}\label{eq:RR}
 h^0(E,\mathcal B)-h^1(E,\mathcal B)=\deg\mathcal B,
 \qquad
 h^1(E,\mathcal B)=h^0(E,\mathcal B^{-1})
\end{equation}
for every line bundle $\mathcal B$ on $E$; here
$h^i(E,\mathcal B)=\dim_{\mathbb C}H^i(E,\mathcal B)$
and $\mathcal B^{-1}$ is the dual line bundle. See
\cite[Chapters~III--IV]{Hartshorne1977}.
A line bundle of negative degree has no nonzero section, since
the zero divisor of a nonzero section is effective and has the
degree of the line bundle. Consequently, when $\deg\mathcal B>0$,
\begin{equation}\label{eq:positive-cohomology}
 H^1(E,\mathcal B)=0,\qquad h^0(E,\mathcal B)=\deg\mathcal B.
\end{equation}
If $\deg\mathcal B\geq2$, then for each point $t$ the positive
degree of $\mathcal B(-t)$ gives
$h^0(\mathcal B)-h^0(\mathcal B(-t))=1$.
Evaluation at $t$ has kernel $H^0(E,\mathcal B(-t))$;
its image is therefore one-dimensional and equals the fiber at $t$.
Thus such a line bundle is globally generated.

\subsection{Divisors and section spaces}

The rational functions on $E$ satisfy
\begin{equation}\label{eq:divisors}
 \divisor(x)=2q-2p,\qquad
 \divisor(y)=q+r_1+r_2-3p.
\end{equation}
At $q,r_1,r_2$, the function $y$ is a local parameter, and the
corresponding factor $x$, $x-1$, or $x-2$ has order two, as follows
from \eqref{eq:curve}. At $p$, use coordinates
$u=X/Y$, $v=Z/Y$. The equation becomes
$v=u(u-v)(u-2v)$, or
\[
 v(1+3u^2-2uv)=u^3.
\]
The derivative of the local equation with respect to $v$ at
$(0,0)$ is nonzero, so $u$ is a local parameter. The factor
$1+3u^2-2uv$ is a unit, and therefore $v$ has order three. Hence
$x=u/v$ has order $-2$ and $y=1/v$ has order $-3$.
These calculations prove \eqref{eq:divisors}.

Set $z=y/x$. Then
\begin{equation}\label{eq:z}
 \divisor(z)=r_1+r_2-q-p,\qquad
 xz=y,\qquad yz=x^2-3x+2.
\end{equation}
Define
\begin{equation}\label{eq:line-bundles}
 \cD=\OO(3p),\qquad
 \cA=\OO(-2p-q),\qquad
 \cL=\cA\otimes\cD=\OO(p-q).
\end{equation}
Equation~\eqref{eq:divisors} gives $\cL^{\otimes2}\simeq\OO$.
On the other hand,
\begin{equation}\label{eq:L-nontrivial}
 \cL\not\simeq\OO.
\end{equation}
Indeed, triviality would give a nonconstant rational function with
divisor $p-q$, hence a nonconstant section of $\OO(q)$.
But \eqref{eq:positive-cohomology} gives $h^0(E,\OO(q))=1$,
and the constants already span this space.

The functions $1,x,y$ are sections of $\cD$. They have distinct
pole orders $0,2,3$ at $p$, so they are linearly independent;
their number is $h^0(E,\cD)=3$.
Similarly, $1,x,z$ form a basis of
$H^0(E,\cA^{-1})=H^0(E,\OO(2p+q))$.
In this case independence follows from the pole of $z$ at $q$
and the pole of $x$ at $p$, and completeness follows again from
degree three and \eqref{eq:positive-cohomology}.

\subsection{The bundle maps}

Consider the matrices
\begin{equation}\label{eq:G-H}
 G=\begin{pmatrix}
 x-3&0&y&3\\
 0&x-\frac23&\frac49&y
 \end{pmatrix},\qquad
 H=\begin{pmatrix}
 -x&z\\
 \frac23z&\frac73-x\\
 z&-1\\
 -\frac23&z
 \end{pmatrix}.
\end{equation}
Every entry of $G$ is a section of $\cD$, and every entry of $H$
is a section of $\cA^{-1}$. They therefore define global bundle
maps
\[
 H:\cA^{\oplus2}\longrightarrow\OO^{\oplus4},\qquad
 G:\OO^{\oplus4}\longrightarrow\cD^{\oplus2}.
\]

\begin{proposition}\label{prop:bundle-sequence}
These maps form a short exact sequence
\begin{equation}\label{eq:bundle-sequence}
 0\longrightarrow\cA^{\oplus2}\xrightarrow{\ H\ }
 \OO^{\oplus4}\xrightarrow{\ G\ }\cD^{\oplus2}
 \longrightarrow0.
\end{equation}
\end{proposition}

\begin{proof}
Direct multiplication gives
\[
 GH=\begin{pmatrix}
 -x^2+3x+yz-2&xz-y\\
 \frac23(xz-y)&-x^2+3x+yz-2
 \end{pmatrix}=0
\]
by \eqref{eq:z}.

On $E\setminus\{p\}$, the bundle $\cD$ has its usual
trivialization as $\OO(3p)$. Let $\Delta_{ij}$ be the determinant
of the submatrix formed by columns $i,j$ of $G$, numbered from
$1$ to $4$. Two of these maximal minors are
\[
 \Delta_{13}=\frac49(x-3),\qquad
 \Delta_{24}=2-3x.
\]
Their combination
\begin{equation}\label{eq:G-minors}
 3\Delta_{13}+\frac49\Delta_{24}=-\frac{28}{9}
\end{equation}
is nonzero. Thus $G$ has rank two at every affine point.
At $p$, the section $y$ is a local generator of $\cD$, since
it has a pole of order exactly three. Dividing the entries of $G$
by $y$ in this trivialization gives the fiber matrix
\[
 (G/y)(p)=\begin{pmatrix}0&0&1&0\\0&0&0&1\end{pmatrix}.
\]
Therefore $G$ is surjective on all of $E$. Its kernel
$\mathcal K$ is a vector bundle of rank two and degree $-6$.

The determinant of the lower two rows of $H$ is $z^2-2/3$.
It is a nonzero rational function, since $z$ has a pole at $p$.
Thus $H$ has generic rank two and, because $GH=0$, factors
through $\mathcal K$. Its kernel is a torsion subsheaf of
the vector bundle $\cA^{\oplus2}$ and is zero. The resulting
inclusion $\cA^{\oplus2}\hookrightarrow\mathcal K$ has equal
ranks and equal degrees, both degrees being $-6$.
Equation~\eqref{eq:length-degree} forces its quotient to have
length zero. Hence it is an isomorphism, proving
\eqref{eq:bundle-sequence}.
\end{proof}

\section{The finite-dimensional modules}\label{sec:modules}

Put
\begin{equation}\label{eq:T}
 \cT=\cD^{\otimes2}\oplus\cD^{\otimes3}.
\end{equation}
The endomorphisms of each summand are the constants, since
$H^0(E,\OO)=\mathbb C$. The two off-diagonal Hom spaces are
\[
 \Hom_E(\cD^{\otimes2},\cD^{\otimes3})=H^0(E,\cD),\qquad
 \Hom_E(\cD^{\otimes3},\cD^{\otimes2})=H^0(E,\cD^{-1})=0.
\]
Consequently
\begin{equation}\label{eq:EndT}
 \End_E(\cT)=
 \begin{pmatrix}\mathbb C&0\\H^0(E,\cD)&\mathbb C\end{pmatrix}
 \simeq\Lambda=\mathbb C Q.
\end{equation}
The isomorphism sends $e_0,e_1$ to the projections onto the
two summands in \eqref{eq:T}, and $a_0,a_1,a_2$ to multiplication
by $1,x,y$ from the first summand to the second. In particular,
$\cT$ is a vector bundle with a left $\Lambda$-action.

For each $\mathcal U\in\{\cA,\OO,\cD\}$, define the left
$\Lambda$-module
\begin{equation}\label{eq:MU}
 M_{\mathcal U}=\Hom_E(\mathcal U,\cT),
 \qquad \lambda\cdot f=\lambda\circ f.
\end{equation}
Its two vertex spaces and its arrow maps are
\begin{align}
 (M_{\mathcal U})_0&=H^0(E,\mathcal U^{-1}\otimes\cD^{\otimes2}),
 & (M_{\mathcal U})_1&=H^0(E,\mathcal U^{-1}\otimes\cD^{\otimes3}),
 \label{eq:vertex-spaces}\\
 (M_{\mathcal U})(a_i)(v)&=s_i v,
 & (s_0,s_1,s_2)&=(1,x,y).\label{eq:arrow-multiplication}
\end{align}
All six line bundles in \eqref{eq:vertex-spaces} have positive
degree. Their dimensions are therefore
\begin{equation}\label{eq:basic-dimensions}
 \underline{\dim}\, M_{\OO}=(6,9),\qquad
 \underline{\dim}\, M_{\cA}=(9,12),\qquad
 \underline{\dim}\, M_{\cD}=(3,6),
\end{equation}
by \eqref{eq:positive-cohomology}.
Set
\begin{equation}\label{eq:M-N}
 M=M_{\OO}^{\oplus2},\qquad
 N=M_{\cA}\oplus M_{\cD}.
\end{equation}
Both modules have dimension vector $(12,18)$ and total dimension
$30$.

\begin{proposition}\label{prop:hom-order}
The modules in \eqref{eq:M-N} satisfy
\eqref{eq:main-square}, \eqref{eq:main-hom-out}, and
\eqref{eq:main-hom-in}.
\end{proposition}

\begin{proof}
For line bundles $\mathcal U,\mathcal V$, one has
$\Ext^1_E(\mathcal U,\mathcal V)
 =H^1(E,\mathcal U^{-1}\otimes\mathcal V)$.
Indeed, an extension splits on an affine cover because
$\mathcal U$ is locally free. Differences of local splittings
form a \v{C}ech cocycle with values in
$\mathcal U^{-1}\otimes\mathcal V$. Changing the splittings
adds a coboundary; conversely, such a cocycle glues the local
direct sums to an extension. This identifies the two groups.
Thus
\[
 \Ext^1_E(\cD,\cT)
 =H^1(E,\cD)\oplus H^1(E,\cD^{\otimes2})=0
\]
by their positive degrees. Applying $\Hom_E(-,\cT)$ to
\eqref{eq:bundle-sequence} gives a short exact sequence of
left $\Lambda$-modules
\begin{equation}\label{eq:module-sequence}
 0\longrightarrow M_{\cD}^{\oplus2}
 \longrightarrow M_{\OO}^{\oplus4}
 \longrightarrow M_{\cA}^{\oplus2}\longrightarrow0.
\end{equation}
The maps are precomposition by $G$ and $H$; these commute with
postcomposition by every element of $\End_E(\cT)$, so they
are indeed $\Lambda$-linear.

Let $X$ be any finite-dimensional $\Lambda$-module. Applying
$\Hom_\Lambda(-,X)$ to \eqref{eq:module-sequence} gives
\[
 0\longrightarrow\Hom_\Lambda(M_{\cA}^{\oplus2},X)
 \longrightarrow\Hom_\Lambda(M_{\OO}^{\oplus4},X)
 \longrightarrow\Hom_\Lambda(M_{\cD}^{\oplus2},X).
\]
The image in the last term has dimension at most that of the
last term. Therefore
\[
 4\dim\Hom_\Lambda(M_{\OO},X)
 \leq2\dim\Hom_\Lambda(M_{\cA},X)
       +2\dim\Hom_\Lambda(M_{\cD},X).
\]
Dividing by two and using \eqref{eq:M-N} proves
\eqref{eq:main-hom-out}. Applying $\Hom_\Lambda(X,-)$ gives
\[
 0\longrightarrow\Hom_\Lambda(X,M_{\cD}^{\oplus2})
 \longrightarrow\Hom_\Lambda(X,M_{\OO}^{\oplus4})
 \longrightarrow\Hom_\Lambda(X,M_{\cA}^{\oplus2}),
\]
and hence
\[
 4\dim\Hom_\Lambda(X,M_{\OO})
 \leq2\dim\Hom_\Lambda(X,M_{\cD})
       +2\dim\Hom_\Lambda(X,M_{\cA}),
\]
which proves \eqref{eq:main-hom-in} after division by two.

To degenerate the middle term of \eqref{eq:module-sequence}
to the direct sum of its ends, put $U=M_{\cD}^{\oplus2}$
and $V=M_{\cA}^{\oplus2}$.
Choose vector-space splittings of \eqref{eq:module-sequence}
at both vertices. The arrow matrices of its middle term then
have the form
\[
 B_i=\begin{pmatrix}U(a_i)&\xi_i\\0&V(a_i)\end{pmatrix},
 \qquad i=0,1,2,
\]
where $\xi_i:V_0\to U_1$ are the extension blocks.
For $t\in\mathbb C$, replace $\xi_i$ by $t\xi_i$.
These matrices form a polynomial family of representations of
$Q$. For $t\ne0$, the change of bases
\[
 g_0(t)=\operatorname{diag}(tI_6,I_{18}),\qquad
 g_1(t)=\operatorname{diag}(tI_{12},I_{24}),
\]
where $I_r$ is the $r\times r$ identity matrix,
sends $B_i$ to $g_1(t)B_i g_0(t)^{-1}
=\left(\begin{smallmatrix}U(a_i)&t\xi_i\\0&V(a_i)\end{smallmatrix}\right)$.
The zero fiber is $U\oplus V\simeq N^{\oplus2}$, whereas each
nonzero fiber is isomorphic to $M^{\oplus2}$. This proves
\eqref{eq:main-square}.
\end{proof}

\section{Reconstruction and exclusion of every common summand}\label{sec:reconstruct}

Use the functor \eqref{eq:Phi} for $C=E$ and the $\Lambda$-bundle
$\cT$ in \eqref{eq:T}. A section of $\Phi(V)$ is a pair of
bundle maps from $V_0\otimes\OO$ and $V_1\otimes\OO$ to
$\cD^{\otimes2}$ and $\cD^{\otimes3}$ which commute with
the three arrows. More explicitly, $\Phi(V)$ is the kernel of
\begin{equation}\label{eq:arrow-kernel}
 \begin{split}
 &(V_0^*\otimes\cD^{\otimes2})
   \oplus(V_1^*\otimes\cD^{\otimes3})
   \longrightarrow (V_0^*\otimes\cD^{\otimes3})^{\oplus3},\\
 &(a,b)\longmapsto
   \bigl(b\circ V(a_i)-s_i a\bigr)_{i=0,1,2}.
 \end{split}
\end{equation}
The notation $\mathcal B_t$ below means the fiber of a bundle
$\mathcal B$ at a point $t\in E$.

\begin{lemma}\label{lem:reconstruction}
For $\mathcal U\in\{\cA,\OO,\cD\}$, the evaluation morphism
\begin{equation}\label{eq:evaluation}
 \mathcal U\longrightarrow\Phi(M_{\mathcal U}),
 \qquad u\longmapsto(f\longmapsto f(u)),
\end{equation}
is an isomorphism of line bundles.
\end{lemma}

\begin{proof}
Fix a point $t\in E$ and write
\[
 S=H^0(E,\cD),\quad
 S_t=H^0(E,\cD(-t)),\quad
 V_0=H^0(E,\mathcal U^{-1}\otimes\cD^{\otimes2}),\quad
 V_1=H^0(E,\mathcal U^{-1}\otimes\cD^{\otimes3}).
\]
The fiber of $\cT$ is a $\Lambda$-module with vertex spaces
$\cD_t^{\otimes2}$ and $\cD_t^{\otimes3}$.
A homomorphism $M_{\mathcal U}\to\cT_t$ is a pair of
linear maps
\[
 a:V_0\longrightarrow\cD_t^{\otimes2},\qquad
 b:V_1\longrightarrow\cD_t^{\otimes3}
\]
such that
\begin{equation}\label{eq:fiber-equations}
 b(sv)=s(t)a(v)\qquad(s\in S,\ v\in V_0).
\end{equation}
The equations for all $s\in S$ are equivalent to those for the
basis $1,x,y$.

Choose $s_*\in S$ with $s_*(t)\ne0$, using the global
generation of $\cD$. Equations~\eqref{eq:fiber-equations}
imply that $b$ vanishes on the subspace
$S_tV_0\subseteq V_1$ spanned by products of sections, and
determine $a$ by
$a(v)=s_*(t)^{-1}b(s_*v)$.
Conversely, suppose that $b$ vanishes on $S_tV_0$ and define
$a$ by this formula. For any $s\in S$, there is a scalar $c$
with $s(t)=c s_*(t)$. Since $s-cs_*\in S_t$, one obtains
$b(sv)=c b(s_*v)=s(t)a(v)$. Hence
\begin{equation}\label{eq:fiber-Hom-quotient}
 \Hom_\Lambda(M_{\mathcal U},\cT_t)
 \simeq\Hom_{\mathbb C}(V_1/S_tV_0,\cD_t^{\otimes3}).
\end{equation}

The bundle $\cD(-t)$ has degree two, has two independent
sections, and is globally generated by
\eqref{eq:positive-cohomology}. Its evaluation sequence, after
choosing a basis of $S_t$, is
\[
 0\longrightarrow\cD^{-1}(t)
 \longrightarrow S_t\otimes\OO
 \longrightarrow\cD(-t)\longrightarrow0.
\]
Indeed, the kernel is a line bundle, and taking determinants
identifies it with $\cD^{-1}(t)$.
Tensoring this sequence with
$\mathcal U^{-1}\otimes\cD^{\otimes2}$ gives
\begin{equation}\label{eq:pencil-sequence}
 0\longrightarrow\mathcal U^{-1}\otimes\cD(t)
 \longrightarrow S_t\otimes\mathcal U^{-1}\otimes\cD^{\otimes2}
 \longrightarrow\mathcal U^{-1}\otimes\cD^{\otimes3}(-t)
 \longrightarrow0.
\end{equation}
The first bundle has degree $4-\deg\mathcal U$, equal to
$7,4,1$ for $\mathcal U=\cA,\OO,\cD$, respectively.
Its first cohomology therefore vanishes. Taking global sections
of \eqref{eq:pencil-sequence} proves
\begin{equation}\label{eq:pencil-image}
 S_tV_0=H^0(E,\mathcal U^{-1}\otimes\cD^{\otimes3}(-t)).
\end{equation}

The line bundle on the right of \eqref{eq:pencil-image} has
degree $8-\deg\mathcal U$, equal to $11,8,5$.
Its first cohomology also vanishes. The restriction sequence at
$t$ consequently gives
\[
 V_1/S_tV_0\simeq(\mathcal U^{-1}\otimes\cD^{\otimes3})_t.
\]
Substitution into \eqref{eq:fiber-Hom-quotient} yields
\begin{equation}\label{eq:fiber-identification}
 \Hom_\Lambda(M_{\mathcal U},\cT_t)
 \simeq\Hom_{\mathbb C}
 \bigl(\mathcal U_t^{-1}\otimes\cD_t^{\otimes3},
                    \cD_t^{\otimes3}\bigr)
 \simeq\mathcal U_t.
\end{equation}
In particular, this Hom space has dimension one at every point.

For $V=M_{\mathcal U}$, the fiber kernel of
\eqref{eq:arrow-kernel} thus has constant dimension one.
Its matrix has constant rank on $E$. Locally, an invertible
minor of this rank permits row and column operations reducing
it to a block identity and a zero block; the larger minors
vanish because $E$ is reduced and they vanish at every point.
The kernel is therefore a line subbundle, and its fibers equal
the kernels of the fiber matrices.
The evaluation map \eqref{eq:evaluation} is a morphism into this
kernel: composition with an endomorphism of $\cT$ commutes with
evaluation. Under \eqref{eq:fiber-identification}, its map on
each fiber is the identity of $\mathcal U_t$. It is consequently a fiberwise
isomorphism of line bundles and hence a global isomorphism.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The construction \eqref{eq:M-N} and
\eqref{eq:basic-dimensions} give the stated dimension vector.
Proposition~\ref{prop:hom-order} proves the degeneration of
the direct squares and both Hom inequalities.
By Lemma~\ref{lem:reconstruction} and additivity,
\begin{equation}\label{eq:Phi-MN}
 \Phi(M)\simeq\OO^{\oplus2},\qquad
 \Phi(N)\simeq\cA\oplus\cD.
\end{equation}
These bundles have the same rank two and the same degree zero.
Their determinants are $\OO$ and $\cL$, respectively.
If any finite-dimensional $Z$ satisfied
$M\oplus Z\degle N\oplus Z$, Proposition~\ref{prop:det-obstruction}
would give $\cL\simeq\OO$, contradicting
\eqref{eq:L-nontrivial}. This proves
\eqref{eq:main-novirtual} for every $Z$.
The integer arrow matrices are exhibited by the section bases
and multiplication rules in Section~\ref{sec:matrices}.
\end{proof}

\section{Explicit section bases and finite matrices}\label{sec:matrices}

For each integer $n\geq3$, use the ordered list
\begin{equation}\label{eq:Bn}
 \mathcal B_n=
 \bigl(x^i\ (0\leq i\leq\lfloor n/2\rfloor);\quad
       x^iy\ (0\leq i\leq\lfloor(n-3)/2\rfloor)\bigr),
\end{equation}
with increasing exponents in each of the two displayed blocks.
Its elements are sections of $\OO(np)$ with distinct pole
orders $0,2,4,\ldots$ and $3,5,7,\ldots$, all at most $n$.
There are $n$ elements, and
$h^0(E,\OO(np))=n$. Thus \eqref{eq:Bn} is a basis.
For $n=8,11$, adjoining $z$ at the end gives a basis
$(\mathcal B_n,z)$ of $H^0(E,\OO(np+q))$:
$z$ has a simple pole at $q$, while every element of
$H^0(E,\OO(np))$ is regular there; the dimensions differ
by one.

The spaces in \eqref{eq:vertex-spaces} therefore have the
following ordered bases.
\begin{center}
\begin{tabular}{@{}ccc@{}}
\toprule
Module & Vertex $0$ & Vertex $1$\\
\midrule
$M_{\cD}$ & $\mathcal B_3$ & $\mathcal B_6$\\
$M_{\OO}$ & $\mathcal B_6$ & $\mathcal B_9$\\
$M_{\cA}$ & $(\mathcal B_8,z)$ & $(\mathcal B_{11},z)$\\
\bottomrule
\end{tabular}
\end{center}
For $s\in\{1,x,y\}$, let $C_{\mathcal U}(s)$ be the
matrix of multiplication by $s$ from the indicated vertex-$0$
basis to the vertex-$1$ basis. A column contains the coordinates
of the product of $s$ with the corresponding source basis
element. These matrices are specified completely by
\begin{equation}\label{eq:matrix-rules}
 y^2=x^3-3x^2+2x,\qquad xz=y,\qquad
 yz=x^2-3x+2.
\end{equation}
Every coefficient in these reductions is an integer. The three
arrow matrices of the two modules are
\begin{equation}\label{eq:final-arrows}
 M(s)=\operatorname{diag}(C_{\OO}(s),C_{\OO}(s)),\qquad
 N(s)=\operatorname{diag}(C_{\cA}(s),C_{\cD}(s)),
 \quad s=1,x,y.
\end{equation}
Each matrix has $18$ rows and $12$ columns.

There is also a direct finite description of the maps in
\eqref{eq:module-sequence}. At a vertex $v=0,1$, denote them by
\[
 J_v:(M_{\cD})_v^{\oplus2}\longrightarrow(M_{\OO})_v^{\oplus4},
 \qquad
 K_v:(M_{\OO})_v^{\oplus4}\longrightarrow(M_{\cA})_v^{\oplus2}.
\]
Write $G_{ij},H_{ij}$ for the entries of the matrices in
\eqref{eq:G-H}. The $(j,i)$ block of $J_v$ is multiplication by $G_{ij}$,
from the basis for $(M_{\cD})_v$ to that for $(M_{\OO})_v$.
The $(j,i)$ block of $K_v$ is multiplication by $H_{ij}$,
from the basis for $(M_{\OO})_v$ to that for $(M_{\cA})_v$.
This reversal of block indices is precomposition of morphisms.
The matrices have the following sizes and ranks:
\begin{center}
\begin{tabular}{@{}ccccc@{}}
\toprule
$v$ & Size of $J_v$ & $\rk J_v$ & Size of $K_v$ & $\rk K_v$\\
\midrule
$0$ & $24\times6$ & $6$ & $18\times24$ & $18$\\
$1$ & $36\times12$ & $12$ & $24\times36$ & $24$\\
\bottomrule
\end{tabular}
\end{center}
Their composites $K_vJ_v$ vanish. For each $s=1,x,y$,
the arrow identities are
\begin{align*}
 J_1 C_{\cD}(s)^{\oplus2}
 &=C_{\OO}(s)^{\oplus4}J_0,\\
 K_1 C_{\OO}(s)^{\oplus4}
 &=C_{\cA}(s)^{\oplus2}K_0.
\end{align*}
These statements also follow from
Proposition~\ref{prop:hom-order}. The following code constructs
the matrices from \eqref{eq:G-H} and \eqref{eq:Bn} and verifies
the finite identities over $\mathbb Q$.

\appendix
\section{SageMath verification}\label{sec:code}

The code uses Laurent-polynomial pairs $(a,b)$ for
$a(x)+b(x)y$. Multiplication is
\[
 (a,b)(c,d)=(ac+x(x-1)(x-2)bd,\ ad+bc).
\]
The ordered monomial bases are those of
Section~\ref{sec:matrices}. Running the complete code below with
\texttt{sage verify\_fd7.sage} constructs all arrow and
exact-sequence matrices and checks their identities and ranks.

\begin{lstlisting}
"""FD7: exact three-Kronecker matrices over QQ.
Run with: sage verify_fd7.sage
No input files, floating-point arithmetic, or random choices are used.
"""
from sage.all import (QQ, LaurentPolynomialRing, matrix,
                      block_matrix, block_diagonal_matrix, zero_matrix)

R = LaurentPolynomialRing(QQ, "x")
x = R.gen()
f = x * (x - 1) * (x - 2)

# A pair (a,b) denotes a(x) + b(x)y, where y^2 = f.
def fun(a=0, b=0):
    return (R(a), R(b))

def add(*values):
    return tuple(sum((v[j] for v in values), R(0)) for j in (0, 1))

def mul(u, v):
    a, b = u
    c, d = v
    return (a*c + f*b*d, a*d + b*c)

def scale(c, u):
    return (QQ(c)*u[0], QQ(c)*u[1])

one, xx, yy, zz = fun(1), fun(x), fun(0, 1), fun(0, x**(-1))

# (i,j) denotes x^i y^j; the displayed order is retained.
def basis(n, extra=False):
    result = [(i, 0) for i in range(n//2 + 1)]
    result += [(i, 1) for i in range((n-3)//2 + 1)]
    return result + ([(-1, 1)] if extra else [])

def monomial(ij):
    i, j = ij
    return fun(x**i, 0) if j == 0 else fun(0, x**i)

def coordinates(u, target):
    pos = {ij: a for a, ij in enumerate(target)}
    out = [QQ(0)] * len(target)
    for j in (0, 1):
        for i, c in u[j].dict().items():
            assert (int(i), j) in pos
            out[pos[(int(i), j)]] += c
    return out

def multiplication(u, source, target):
    cols = [coordinates(mul(u, monomial(ij)), target) for ij in source]
    return matrix(QQ, cols).transpose()

B = {"O": [basis(6), basis(9)],
     "D": [basis(3), basis(6)],
     "A": [basis(8, True), basis(11, True)]}
arrows = {u: [multiplication(s, *B[u]) for s in (one, xx, yy)]
          for u in B}
assert {u: tuple(map(len, B[u])) for u in B} == {
    "O": (6, 9), "D": (3, 6), "A": (9, 12)}

G = [[fun(x-3), fun(), yy, fun(3)],
     [fun(), fun(x-QQ(2)/3), fun(QQ(4)/9), yy]]
H = [[fun(-x), zz],
     [scale(QQ(2)/3, zz), fun(QQ(7)/3-x)],
     [zz, fun(-1)],
     [fun(-QQ(2)/3), zz]]
GH = [[add(*(mul(G[i][r], H[r][j]) for r in range(4)))
       for j in range(2)] for i in range(2)]
assert GH == [[fun(), fun()], [fun(), fun()]]

# Two maximal minors of G have a nonzero constant combination.
def minor(i, j):
    return add(mul(G[0][i], G[1][j]),
               scale(-1, mul(G[0][j], G[1][i])))
assert add(scale(3, minor(0, 2)),
           scale(QQ(4)/9, minor(1, 3))) == fun(-QQ(28)/9)

# Precomposition by a bundle matrix reverses its block indices.
def precomposition(F, source, target):
    return block_matrix([[multiplication(F[j][i], source, target)
                          for j in range(len(F))]
                         for i in range(len(F[0]))])

J = [precomposition(G, B["D"][v], B["O"][v]) for v in (0, 1)]
K = [precomposition(H, B["O"][v], B["A"][v]) for v in (0, 1)]
for v in (0, 1):
    assert J[v].rank() == J[v].ncols()
    assert K[v].rank() == K[v].nrows()
    assert J[v].ncols() + K[v].nrows() == J[v].nrows()
    assert K[v]*J[v] == zero_matrix(QQ, K[v].nrows(), J[v].ncols())

def copies(A, n):
    return block_diagonal_matrix([A]*n)

for i in range(3):
    assert J[1]*copies(arrows["D"][i], 2) == \
           copies(arrows["O"][i], 4)*J[0]
    assert K[1]*copies(arrows["O"][i], 4) == \
           copies(arrows["A"][i], 2)*K[0]

M = [copies(a, 2) for a in arrows["O"]]
N = [block_diagonal_matrix([arrows["A"][i], arrows["D"][i]])
     for i in range(3)]
for a in M + N:
    assert (a.nrows(), a.ncols()) == (18, 12)
    assert all(c.denominator() == 1 for c in a.list())
assert [a.rank() for a in J] == [6, 12]
assert [a.rank() for a in K] == [18, 24]
print("GH=0; both vertex sequences are exact; all arrows commute.")
print("M and N: three integer 18-by-12 arrows each.")
print("Ranks J:", [a.rank() for a in J], "Ranks K:", [a.rank() for a in K])
\end{lstlisting}

\endgroup

\noindent
Zhili College, Tsinghua University, Beijing 100084, China\par
\noindent\textit{Email address:}\enspace
\mbox{\href{mailto:tangqy24@mails.tsinghua.edu.cn}{\texttt{tangqy24@mails.tsinghua.edu.cn}}}\par

\begin{thebibliography}{99}
\small
\raggedright
\setlength{\itemsep}{2pt}

\bibitem{BGL1987}
D.~Baer, W.~Geigle and H.~Lenzing,
The preprojective algebra of a tame hereditary Artin algebra,
\textit{Comm. Algebra} \textbf{15} (1987), nos.~1--2, 425--457.
\href{https://doi.org/10.1080/00927878708823425}{doi:10.1080/00927878708823425}.

\bibitem{CB2013}
W.~Crawley-Boevey,
Monodromy for systems of vector bundles and multiplicative
preprojective algebras,
\textit{Bull. Lond. Math. Soc.} \textbf{45} (2013), no.~2, 309--317.
\href{https://doi.org/10.1112/blms/bds089}{doi:10.1112/blms/bds089}.

\bibitem{CBS2006}
W.~Crawley-Boevey and P.~Shaw,
Multiplicative preprojective algebras, middle convolution and the
Deligne--Simpson problem,
\textit{Adv. Math.} \textbf{201} (2006), no.~1, 180--208.
\href{https://doi.org/10.1016/j.aim.2005.02.003}{doi:10.1016/j.aim.2005.02.003}.

\bibitem{DR1980}
V.~Dlab and C.~M.~Ringel,
The preprojective algebra of a modulated graph,
in \textit{Representation Theory II} (Ottawa, 1979),
Lecture Notes in Mathematics \textbf{832},
Springer, Berlin, 1980, 216--231.
\href{https://doi.org/10.1007/BFb0088465}{doi:10.1007/BFb0088465}.

\bibitem{GP1979}
I.~M.~Gel'fand and V.~A.~Ponomarev,
Model algebras and representations of graphs,
\textit{Funct. Anal. Appl.} \textbf{13} (1979), no.~3, 157--166.
\href{https://doi.org/10.1007/BF01077482}{doi:10.1007/BF01077482}.

\bibitem{Kaplan2023}
D.~Kaplan,
Multiplicative preprojective algebras of Dynkin quivers,
\textit{J. Pure Appl. Algebra} \textbf{227} (2023), no.~1, article 107146.
\href{https://doi.org/10.1016/j.jpaa.2022.107146}{doi:10.1016/j.jpaa.2022.107146}.

\bibitem{KS2023}
D.~Kaplan and T.~Schedler,
Multiplicative preprojective algebras are 2-Calabi--Yau,
\textit{Algebra Number Theory} \textbf{17} (2023), no.~4, 831--883.
\href{https://doi.org/10.2140/ant.2023.17.831}{doi:10.2140/ant.2023.17.831}.

\bibitem{Ringel1998}
C.~M.~Ringel,
The preprojective algebra of a quiver,
in \textit{Algebras and Modules II} (Geiranger, 1996),
CMS Conference Proceedings \textbf{24},
American Mathematical Society, Providence, RI, 1998, 467--480.

\bibitem{Shaw2005}
P.~H.~C.~Shaw,
\textit{Generalisations of Preprojective Algebras},
Ph.D. thesis, University of Leeds, September 2005.
\url{https://www.math.uni-bielefeld.de/~wcrawley/shaw-thesis.pdf}.

\end{thebibliography}

\begin{thebibliography}{99}
\small
\setlength{\itemsep}{2pt}

\bibitem{AlvarezConsulKing2007}
L. \'Alvarez-C\'onsul and A. King,
A functorial construction of moduli of sheaves,
\emph{Invent. Math.} \textbf{168} (2007), no.~3, 613--666.
\href{https://doi.org/10.1007/s00222-007-0042-5}{doi:10.1007/s00222-007-0042-5}.

\bibitem{Bongartz1995}
K. Bongartz, Degenerations for representations of tame quivers,
\emph{Ann. Sci. \'Ecole Norm. Sup.} (4) \textbf{28} (1995), no.~5, 647--668.
\href{https://doi.org/10.24033/asens.1728}{doi:10.24033/asens.1728}.

\bibitem{Bongartz1996}
K. Bongartz, On degenerations and extensions of finite dimensional modules,
\emph{Adv. Math.} \textbf{121} (1996), no.~2, 245--287.
\href{https://doi.org/10.1006/aima.1996.0053}{doi:10.1006/aima.1996.0053}.

\bibitem{DKMV2023}
H. Derksen, I. Klep, V. Makam and J. Vol\v{c}i\v{c},
Ranks of linear matrix pencils separate simultaneous similarity orbits,
\emph{Adv. Math.} \textbf{415} (2023), article 108888.
\href{https://doi.org/10.1016/j.aim.2023.108888}{doi:10.1016/j.aim.2023.108888}.

\bibitem{Hartshorne1977}
R. Hartshorne, \emph{Algebraic Geometry},
Graduate Texts in Mathematics \textbf{52}, Springer-Verlag,
New York--Heidelberg, 1977.
\href{https://doi.org/10.1007/978-1-4757-3849-0}{doi:10.1007/978-1-4757-3849-0}.

\bibitem{NornesOppermann2017}
N. M. Nornes and S. Oppermann,
Degenerations of submodules and composition series,
\emph{Algebr. Represent. Theory} \textbf{20} (2017), no.~4, 803--819.
\href{https://doi.org/10.1007/s10468-017-9677-0}{doi:10.1007/s10468-017-9677-0}.

\bibitem{Riedtmann1986}
C. Riedtmann, Degenerations for representations of quivers with relations,
\emph{Ann. Sci. \'Ecole Norm. Sup.} (4) \textbf{19} (1986), no.~2, 275--301.
\href{https://doi.org/10.24033/asens.1508}{doi:10.24033/asens.1508}.

\bibitem{Schroer2023}
J. Schr\"oer, \emph{Atlas of Finite-Dimensional Algebras},
version of December 29, 2023.
\href{https://www.math.uni-bonn.de/people/schroer/fd-atlas-files/FD_Atlas.pdf}{Author's electronic edition}.

\bibitem{SmaloValenta2006}
S. O. Smal\o{} and A. Valenta,
Finitely presented functors and degenerations,
\emph{Comm. Algebra} \textbf{34} (2006), no.~5, 1861--1889.
\href{https://doi.org/10.1080/00927870500542838}{doi:10.1080/00927870500542838}.

\bibitem{Zwara1999}
G. Zwara, Degenerations for modules over representation-finite algebras,
\emph{Proc. Amer. Math. Soc.} \textbf{127} (1999), no.~5, 1313--1322.
\href{https://doi.org/10.1090/S0002-9939-99-04714-0}{doi:10.1090/S0002-9939-99-04714-0}.

\bibitem{Zwara2000}
G. Zwara, Degenerations of finite-dimensional modules are given by extensions,
\emph{Compositio Math.} \textbf{121} (2000), no.~2, 205--218.
\href{https://doi.org/10.1023/A:1001778532124}{doi:10.1023/A:1001778532124}.

\end{thebibliography}
\end{document}